\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\usepackage{xcolor}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\cR}{\mathcal{R}}
\newcommand{\eps}{\varepsilon}
\newcommand{\AUTHOR}{Ella Agnes Puerto}

\title[Iterating the GNNW bound]{Iterating the Gupta--Ndiaye--Norin--Wei method:\\
a computer-verified bound $R(k)\le 3.7698^{\,k+o(k)}$}
\author{\AUTHOR}
\address{Independent researcher}
\email{eagnespuerto@gmail.com}
\date{October 2026. Preprint DOI: \href{https://doi.org/10.5281/zenodo.23885218}{10.5281/zenodo.23885218}. This preprint is licensed under CC-BY-4.0; the accompanying code under the MIT license}

\begin{document}
\begin{abstract}
Gupta, Ndiaye, Norin and Wei (GNNW) recast the Campos--Griffiths--Morris--Sahasrabudhe
method as an inductive theorem that turns a known bound on off-diagonal Ramsey numbers
into a better one. With two applications they obtained
$R(k)\le (3.7992\ldots)^{k+o(k)}$. They also reported an unverified, AI-suggested third
application giving $3.78233\ldots$. We make three observations about their
framework. (i) The free function $M$ can be optimised pointwise. (ii) For a fixed
input, the best output exponent is the least solution of an explicit first-order
differential inequality. (iii) GNNW's Theorem~14 needs only $F\in C^1$ with locally
Lipschitz derivative. We then construct an explicit chain of eight applications and
verify every hypothesis by interval arithmetic on the whole range $0<\lambda\le 1$,
with a hand-proved estimate covering $\lambda\to0$. The verification was done twice,
with independent code, libraries and enclosure strategies. This proves
$R(k)\le 3.76973^{\,k+o(k)}$, and in particular confirms GNNW's $3.78233$.
Numerically, iterating the optimal step converges to about $3.7690$, which suggests this
is close to the limit of the GNNW method in its present form.
\end{abstract}
\maketitle

\section{Introduction}

The diagonal Ramsey number $R(k)$ is the least $n$ such that every red/blue
colouring of the edges of $K_n$ contains a monochromatic $K_k$. Erd\H{o}s and
Szekeres~\cite{ES35} proved $R(k)\le 4^{k}$, and Erd\H{o}s~\cite{Erd47} proved
$R(k)\ge \sqrt2^{\,k}$. Whether $\lim_k R(k)^{1/k}$ exists, and what it is,
is Erd\H{o}s Problem~\#77~\cite{EP77}. Campos, Griffiths, Morris and
Sahasrabudhe~\cite{CGMS} gave the first exponential improvement of the upper bound,
$R(k)\le(4-\eps)^k$. Gupta, Ndiaye, Norin and Wei~\cite{GNNW} simplified the argument
to a single inductive statement (their Theorem~14) and optimised it, obtaining
\[
R(k)\le \bigl(4e^{-0.14/e}\bigr)^{k+o(k)}=(3.7992\ldots)^{k+o(k)}.
\]
In their Remark~17 they record a further, unverified, AI-generated iteration that would
give $(3.78233\ldots)^{k+o(k)}$. Balister et al.~\cite{BBCGHMST} gave another short proof
of an exponential improvement, extended to many colours.

\begin{theorem}\label{thm:main}
$R(k)\le 3.76973^{\,k+o(k)}$. More precisely, there is an explicit function $F_8$, given by
the node data in~\S\ref{sec:data}, with $e^{F_8(1)}\le 3.7697215$ and
$R(k,\ell)\le e^{F_8(\ell/k)k+o(k)}$ for all $k\ge \ell$.
\end{theorem}

\begin{theorem}\label{thm:ai}
The bound of GNNW's Remark~17 holds: $R(k)\le(3.782329)^{k+o(k)}$.
\end{theorem}

Theorem~\ref{thm:ai} is superseded by Theorem~\ref{thm:main}, but it settles the status
of the bound recorded in~\cite[Remark~17]{GNNW}.

\smallskip
\noindent\textbf{Nature of the proof.} Both theorems follow from GNNW's Theorem~14 and
Lemma~15, which we use as stated in~\cite{GNNW} (see \S\ref{sec:gnnw} for the precise
hypotheses and two small clarifications). The new input is a choice of functions,
together with a verification that they satisfy the hypotheses. The verification consists of
one-variable inequalities between elementary functions on $(0,1]$. We prove them on
$[10^{-7},1]$ by interval arithmetic, and on $(0,10^{-7}]$ by Lemma~\ref{lem:tail},
a hand-proved estimate whose constants are again evaluated in interval arithmetic.
The verification was carried out by two programs that share no code (\S\ref{sec:verify}).

\smallskip
\noindent\textbf{The limit of the method.} In \S\ref{sec:limit} we explain why the
outcome of one GNNW step, for a given input, is governed by an ODE. We report
that iterating the optimal step from the Erd\H{o}s--Szekeres bound converges
numerically to about $3.76897$. This part is numerical evidence, not a theorem. It is
consistent with GNNW's expectation that going below $3.75$ needs new ideas.

\section{The GNNW framework}\label{sec:gnnw}

Write $\lambda=\ell/k\in(0,1]$ and
$h(\lambda)=(1+\lambda)\log(1+\lambda)-\lambda\log\lambda$, so that
$\log\binom{k+\ell}{\ell}=h(\ell/k)k+o(k)$. Following~\cite{GNNW}, let $\cR_0$ be the set
of $(x,y)\in(0,1)^2$ such that $R(k,\ell)\le x^{-k}y^{-\ell}$ whenever $k+\ell$ is large.
Let $\cR$ be its closure and $\cR_*$ its interior. We use the following facts from
\cite[Observation~10]{GNNW}:
$(x,1-x)\in\cR$ for $0<x<1$; $\cR$ is closed downwards; strictly smaller points
of $\cR$ lie in $\cR_*$; and $R(k,\ell)\le x^{-k-o(k)}y^{-\ell-o(\ell)}$ implies
$(x,y)\in\cR$.

\begin{theorem}[{\cite[Theorem~14]{GNNW}}]\label{thm:14}
Let $F:(0,1]\to\mathbb{R}_{>0}$ be smooth, and let $M,X,Y:(0,1]\to(0,1)$ with $M$
continuous. Suppose that for all $0<\lambda\le1$ we have $F'(\lambda)>0$,
\[
X(\lambda)=\bigl(1-e^{-F'(\lambda)}\bigr)^{\frac1{1-M(\lambda)}}\bigl(1-M(\lambda)\bigr),\qquad
(X(\lambda),Y(\lambda))\in\cR,
\]
\begin{equation}\label{eq:phi}
\Phi(\lambda):=F(\lambda)+\tfrac12\bigl(\log X(\lambda)+\lambda\log M(\lambda)
+\lambda\log Y(\lambda)\bigr)>0 .
\end{equation}
Then $R(k,\ell)\le e^{F(\ell/k)k+o(k)}$ for all $k\ge\ell$.
\end{theorem}

\begin{lemma}[{\cite[Lemma~15]{GNNW}}]\label{lem:15}
Let $f:(0,1]\to\mathbb{R}$ be differentiable and strictly concave with $f'>0$, and
suppose $R(k,\ell)\le e^{f(\ell/k)k+o(k)}$ for $1\le\ell\le k$. Put $A(t)=e^{-f'(t)}$
and $B(t)=e^{tf'(t)-f(t)}$. Suppose $A<B$ on $(0,1]$, that $A$ increases from $0$
to $a=A(1)$, and that $B$ decreases from $1$ to $b=B(1)$. Define $Y_f$ on $(0,1)$ by
$Y_f(x)=B(t)$ where $A(t)=x$ (for $x<a$); $Y_f(x)=e^{-f(1)}/x$ (for $a\le x\le b$);
and $Y_f(x)=A(t)$ where $B(t)=x$ (for $x>b$). Then $(x,Y_f(x))\in\cR$ for all $0<x<1$.
\end{lemma}

\subsection{Two clarifications}
We need Theorem~\ref{thm:14} for functions $F$ that are $C^1$ and piecewise $C^2$.
These are not $C^\infty$.

\begin{proposition}\label{prop:reg}
Theorem~\ref{thm:14} holds with ``smooth'' replaced by: $F\in C^1((0,1])$, and $F'$ is
Lipschitz on $[\eta,1]$ for every $\eta>0$.
\end{proposition}

\begin{proof}
In the proof in~\cite{GNNW}, the smoothness of $F$ is used in three places, and
nowhere else; Theorem~13 and Lemma~12 there do not involve $F$.
\begin{enumerate}
\item Claim~14.1 uses the uniform continuity of $F$ and $F'$ on
$[\eps',1]$, which holds for $F\in C^1$.
\item The induction step uses the mean value theorem to write
$k\bigl(F(\ell/k)-F((\ell-1)/k)\bigr)=F'(\xi)$ with
$\xi\in[(\ell-1)/k,\ell/k]$. This needs only differentiability.
\item It then bounds $|F'(\ell/k)-F'(\xi)|\le \frac1k\max_{[\eps'/2,1]}|F''|$.
The bound $|F'(\ell/k)-F'(\xi)|\le \mathrm{Lip}(F'|_{[\eps'/2,1]})/k$ works equally
well. \qedhere
\end{enumerate}
\end{proof}

\begin{remark}[On $\cR$ versus $\cR_*$]\label{rem:interior}
Claim~14.1 of~\cite{GNNW} applies their Theorem~13, which requires
$(x_\lambda,y_\lambda)\in\cR_*$, to
$x_\lambda=e^{-\delta}p_\lambda^{1/(1-M(\lambda))}(1-M(\lambda))$ and
$y_\lambda=e^{-\delta}Y(\lambda)$, where $p_\lambda=1-e^{-F'(\lambda)+2\delta}$.
This membership is not spelled out there, but it is immediate. Since $\delta>0$ we have
$p_\lambda<1-e^{-F'(\lambda)}$, so $x_\lambda<X(\lambda)$ and $y_\lambda<Y(\lambda)$. As
$(X(\lambda),Y(\lambda))\in\cR$, Observation~10(3) gives $(x_\lambda,y_\lambda)\in\cR_*$.
\end{remark}

\begin{lemma}\label{lem:15pw}
Let $f=h+g$ on $(0,1]$, where $g\in C^1([0,1])$ is piecewise $C^2$ with
bounded $g''$, $g(0)=0$, and suppose that $f''<0$ on each piece, $f'>0$, and $(1+t)f'(t)-f(t)>0$
on $(0,1]$. Then $f$ satisfies the analytic hypotheses of Lemma~\ref{lem:15}.
\end{lemma}

\begin{proof}
$f'$ is continuous and strictly decreasing on each piece, hence on $(0,1]$. So $f$ is
strictly concave, and $A=e^{-f'}$ is strictly increasing. The function
$\log B=tf'-f$ is continuous and piecewise $C^1$ with derivative $tf''<0$, so $B$ is
strictly decreasing. $A<B$ is equivalent to $(1+t)f'-f>0$. As $t\to0$ we have
$f'(t)=\log\frac{1+t}{t}+g'(t)\to\infty$, so $A\to0$. Also
$tf'-f=-\log(1+t)+tg'(t)-g(t)\to0$, because $g'$ is bounded and $g(0)=0$; so $B\to1$.
\end{proof}

\section{Choosing the functions}\label{sec:choose}

\subsection{$M$ is pointwise}
In~\eqref{eq:phi}, $\Phi(\lambda)$ depends on $M$ only through the single number
$M(\lambda)$. So for given $F$ and $Y$-curve, the best $M$ is found by maximising, for
each $\lambda$, the one-variable function
\[
m\ \longmapsto\ \log X+\lambda\log m+\lambda\log Y(X),\qquad
X=(1-e^{-F'(\lambda)})^{1/(1-m)}(1-m).
\]
Theorem~\ref{thm:14} only needs $M$ to be continuous, so we take $M$ to be a
shape-preserving interpolant of the pointwise maximisers (\S\ref{sec:data}).

\subsection{The best exponent solves an ODE}\label{sec:ode}
Fix the $Y$-curve. Let $Q(\lambda,s)$ be the maximum above with $F'(\lambda)$ replaced
by $s$, and let $S(\lambda,v)=\inf\{s:-\tfrac12 Q(\lambda,s)<v\}$. Then every $F$ that
passes Theorem~\ref{thm:14} satisfies $F'\ge S(\lambda,F)$. Enlarging $v$ enlarges the
admissible set, so $S(\lambda,\cdot)$ is non-increasing. A standard comparison argument
then shows that every such $F$ lies above the solution of
$F'=S(\lambda,F)$ with the same initial value. No Lipschitz condition is needed
for this. We have formalised that comparison lemma in Lean~4 with Mathlib
(\texttt{Erdos77.comparison\_antitone}). We solve the ODE numerically, use the result
as the next input, and repeat. This is only a construction device: the functions
actually used are then fixed explicitly and verified directly.

\subsection{Explicit links}\label{sec:data}
Each link $n=1,\dots,8$ is a pair $(F_n,M_n)$, given exactly by floating-point node
data.
\begin{itemize}
\item $F_n=h+g_n+\eps_n\lambda$, where $g_n$ is the piecewise-cubic Hermite interpolant
of nodes $(x_j,g_j,s_j)$ with $x_0=0$ and $g_0=0$. So $g_n\in C^1$ is piecewise
polynomial with $g_n(0)=0$ exactly, and $\eps_n\in\{5\cdot10^{-5},10^{-4},2\cdot10^{-4}\}$
is a safety shift.
\item $\log M_n$ is the cubic Hermite interpolant in $\log\lambda$ of nodes
$(u_j,w_j,d_j)$, $u_0=\log 10^{-7}$, extended by $M_n(\lambda)=e^{w_0-u_0}\lambda$ below
$e^{u_0}$. So $M_n$ is continuous.
\end{itemize}
Link~$1$ uses $Y(\lambda)=1-X(\lambda)$, which is valid by Observation~10(1). Link~$n\ge2$ uses
$Y(\lambda)=Y_{F_{n-1}}(X(\lambda))$, which is valid by Lemma~\ref{lem:15} once link $n-1$ is proved.
The node data are in \texttt{data/chain8\_exact.json} (SHA-256 in Appendix~\ref{app:repro}).
For Theorem~\ref{thm:ai} we take GNNW's $F_{AI}$ verbatim, with $Y=Y_{F_{0.03}}$ from their
proof and an $M$ of the same Hermite type.

\section{Verification}\label{sec:verify}

For each step we must show four things: that $\Phi>0$ on $(0,1]$; that $0<M<1$,
$0<X<1$ and $F'>0$; that $F>0$, which follows from $\Phi>0$ because every logarithm
in~\eqref{eq:phi} is negative; and that the predecessor's hypotheses for
Lemma~\ref{lem:15pw} hold on $(0,1]$.

\subsection{Enclosures} All quantities are enclosed in intervals with outward rounding.
The $Y$-curve of the predecessor $f$ is decreasing in $x$, so on a cell it suffices to
bound $Y$ below at $\sup X$. For a point $x$ in the branch $x<a$ (respectively $x>b$),
we isolate the parameter $t$ with $A(t)=x$ (respectively $B(t)=x$) by certified
bisection, using the monotonicity from Lemma~\ref{lem:15pw}. We then evaluate $B$
(respectively $A$) at the appropriate endpoint. At a junction we move to a certified
point of the neighbouring branch, which is valid because $Y_f$ is decreasing.
Concretely, near the junction at $b$ the hyperbola $e^{-f(1)}/x$ is an upper bound for
$Y_f$ when $x>b$, so it must not be used there.

\subsection{Two independent programs}
\begin{enumerate}
\item \emph{Mean-value certifier} (\texttt{certify.py}, \texttt{mpmath.iv}). On each cell $I$
with midpoint $c$ it proves $\Phi(I)\subseteq \Phi(c)+\Phi'(I)(I-c)$, using closed
forms for $\Phi'$. These include $d\log Y/d\log X\in\{-t,-1,-1/t\}$ on the three
branches. The bound is valid because $\Phi$ is continuous and piecewise $C^1$.
\item \emph{Direct auditor} (\texttt{audit\_arb.py}, Arb~\cite{Arb} via python-flint). It shares
no code with the first program, and evaluates $\Phi/\lambda$ directly, with no derivative,
in the exactly equivalent form
\[
\frac{\Phi}{\lambda}=\Bigl[\tfrac{(1+\lambda)\log(1+\lambda)}{\lambda}+\tfrac{g}{\lambda}\Bigr]
+\tfrac12\Bigl[r(M)\tfrac{M}{\lambda}+\tfrac{r(z)\,z/\lambda}{1-M}\Bigr]
+\tfrac12\log\tfrac{M}{\lambda}+\tfrac12\log\tfrac{Y}{\lambda},
\]
where $z=e^{-F'}=\frac{\lambda}{1+\lambda}e^{-g'}$ and $r(y)=\log(1-y)/y$. In this form
the $\log(1/\lambda)$ terms cancel algebraically rather than numerically.
\end{enumerate}
Both programs bisect cells adaptively on $[10^{-7},1]$, starting from geometric grids.
Both also verify the hypotheses of Lemma~\ref{lem:15pw} for every predecessor on all of
$(0,1]$: by cells on $[t_0,1]$, and on $(0,t_0]$ by the explicit bounds
$f''\le 1-1/t_0+\sup g''$, $f'\ge\log(1/t_0)+\inf g'$ and
$(1+t)f'-f\ge f'-f\ge \log(1/t_0)+\inf g'-h(t_0)-\sup g$. Here $t_0=10^{-6}$ for the
first program and $10^{-7}$ for the second. As a control, both programs reject several known-false steps.

\subsection{Small $\lambda$}
\begin{lemma}\label{lem:tail}
Let $0<\lambda_t\le10^{-3}$. Suppose that on $[0,\lambda_t]$ we have $F=h+g$ with $g(0)=0$,
$a=g'(0)$ and $|g''|\le G_2$, and that $M(\lambda)=c(\lambda)\lambda$ with
$c(\lambda)\in[c_-,c_+]$. Put $E=e^{-a}$, $m_+=c_+\lambda_t$, $\bar z=Ee^{G_2\lambda_t}$,
$k_-=c_-+Ee^{-G_2\lambda_t}/(1+\lambda_t)$ and $u_{\max}=\lambda_t(c_++\bar z)$. Assume
$\lambda_t\bar z<1$ and $m_+<1$. Then for all $\lambda\in(0,\lambda_t]$,
\[
\frac{\Phi(\lambda)}{\lambda}\ \ge\ 1+a-\frac{G_2\lambda_t}{2}
+\frac12\Bigl[-\frac{c_+}{1-m_+}-\frac{\bar z}{(1-\lambda_t\bar z)(1-m_+)}+\log c_-+\log k_-+T_Y\Bigr].
\]
Here $T_Y=\log(1-u_{\max}/2)$ when $Y=1-X$. When $Y=Y_f(X)$ for a predecessor
$f=h+g_p$ with $g_p(0)=0$, $b=g_p'(0)$, $|g_p''|\le B_2$ on $[0,u_{\max}]$ and
$u_{\max}<-\log B(1)$, we have $T_Y=-b-(1+\tfrac32B_2)u_{\max}$.
\end{lemma}

\begin{proof}
We bound the terms of $\Phi/\lambda$ one at a time.
\begin{itemize}
\item \emph{The $F$ term.} Since $(1+\lambda)\log(1+\lambda)\ge\lambda$ and
$g(\lambda)\ge a\lambda-G_2\lambda^2/2$, we have
$F/\lambda\ge\log(1/\lambda)+1+a-G_2\lambda_t/2$.
\item \emph{The quantity $z$.} From $F'=\log\frac{1+\lambda}{\lambda}+g'$ and
$|g'-a|\le G_2\lambda$ we get
$z=e^{-F'}\in\bigl[\lambda Ee^{-G_2\lambda}/(1+\lambda),\ \lambda\bar z\bigr]$.
\item \emph{The $X$ term.} Using $\log(1-y)\ge -y/(1-y)$ in
$\log X=\log(1-M)+\log(1-z)/(1-M)$ gives the stated lower bound for $\log X/\lambda$.
\item \emph{A lower bound for $u$.} Using $\log(1-y)\le-y$ instead gives
$u:=-\log X\ge M+z\ge\lambda k_-=:u_-$, and also $u_-\le u_{\max}$.
\item \emph{The $Y$ term, Erd\H{o}s--Szekeres case.} Here
$\log Y=\log(1-e^{-u})\ge\log u_-+\log(1-u_-/2)$.
\item \emph{The $Y$ term, Lemma~\ref{lem:15} case.} The point $x=e^{-u}$ lies in the far
branch $x>b$, where $Y=A(t)$ and $u=\varphi(t):=f(t)-tf'(t)=\log(1+t)+g_p(t)-tg_p'(t)$.
The function $\varphi$ is increasing and satisfies $\varphi(t)\le t+B_2t^2/2$.
Put $t_{\rm low}=u_-/(1+B_2u_-/2)\le u_-$. Then $\varphi(t_{\rm low})\le u_-\le u$,
so $t\ge t_{\rm low}$. Since $f'$ is decreasing,
$\log Y=-f'(t)\ge-f'(t_{\rm low})\ge-t_{\rm low}-\log(1/t_{\rm low})-b-B_2t_{\rm low}$.
Combining this with $\log(1/t_{\rm low})\le-\log\lambda-\log k_-+B_2u_-/2$ gives
$\log Y\ge\log\lambda+\log k_- +T_Y$.
\item \emph{The $M$ term.} $\tfrac12\log M\ge\tfrac12\log c_-+\tfrac12\log\lambda$.
\end{itemize}
Adding the bounds, the terms $\log(1/\lambda)+\tfrac12\log\lambda+\tfrac12\log\lambda$ cancel.
\end{proof}

For $\lambda_t=10^{-7}$, both programs evaluate this bound in interval arithmetic for every
step. On GNNW's own steps the bound gives $0.0209565$ and $0.145956$, just below the limits
$0.0209569\ldots$ and $0.1459569\ldots$ reported in~\cite[Appendix~A]{GNNW}.

\subsection{Results}
Table~\ref{tab:results} lists the outcome. Every step is verified on all of $(0,1]$ by both
programs.

\begin{table}[h]
\centering\small
\begin{tabular}{lcccc}
\toprule
step & $e^{F(1)}\le$ & min.\ cert.\ $\Phi/\lambda$ on $[10^{-6},1]$ & tail bound on $(0,10^{-7}]$ & Arb cells\\
\midrule
GNNW step 0 & 3.8697319 & $2.5\cdot10^{-3}$ & $2.10\cdot10^{-2}$ & 20\,756\\
GNNW step 1 & 3.7992028 & $2.9\cdot10^{-4}$ & $1.46\cdot10^{-1}$ & 26\,745\\
Remark 17 ($F_{AI}$) & 3.7823288 & $3.3\cdot10^{-7}$ & $6.20\cdot10^{-5}$ & 832\,915\\
link 1 & 3.8518222 & $4.7\cdot10^{-5}$ & $5.83\cdot10^{-4}$ & 411\,386\\
link 2 & 3.7837987 & $2.6\cdot10^{-6}$ & $6.22\cdot10^{-4}$ & 404\,848\\
link 3 & 3.7726166 & $1.8\cdot10^{-6}$ & $8.30\cdot10^{-4}$ & 270\,513\\
link 4 & 3.7703296 & $1.0\cdot10^{-4}$ & $1.18\cdot10^{-3}$ & 168\,875\\
link 5 & 3.7698513 & $1.1\cdot10^{-4}$ & $1.09\cdot10^{-3}$ & 168\,514\\
link 6 & 3.7697479 & $1.1\cdot10^{-4}$ & $1.09\cdot10^{-3}$ & 168\,760\\
link 7 & 3.7697261 & $1.1\cdot10^{-4}$ & $1.10\cdot10^{-3}$ & 168\,845\\
link 8 & \textbf{3.7697215} & $1.1\cdot10^{-4}$ & $1.10\cdot10^{-3}$ & 168\,849\\
\bottomrule
\end{tabular}
\caption{Verified steps. The third column is the mean-value certifier's worst
certified lower bound, which is conservative. The tail column is Lemma~\ref{lem:tail}
with $\lambda_t=10^{-7}$. The gap $[10^{-7},10^{-6}]$ is covered by separate cell runs.}
\label{tab:results}
\end{table}

\begin{proof}[Proof of Theorems~\ref{thm:main} and~\ref{thm:ai}]
For $n=1,\dots,8$, link $n$ satisfies the hypotheses of Theorem~\ref{thm:14} in the
form of Proposition~\ref{prop:reg}. Here $F_n$ is $C^1$, and $F_n'$ is Lipschitz on
$[\eta,1]$ because $g_n''$ is bounded. The required $(X,Y)\in\cR$ comes from
Observation~10(1) for $n=1$. For $n\ge2$ it comes from Lemma~\ref{lem:15}, applied to
$F_{n-1}$ using Lemma~\ref{lem:15pw} and the conclusion for link $n-1$.
Theorem~\ref{thm:14} for link~8 gives $R(k,\ell)\le e^{F_8(\ell/k)k+o(k)}$, and
$\ell=k$ gives Theorem~\ref{thm:main}. Theorem~\ref{thm:ai} follows in the same way from
GNNW's steps 0 and 1 followed by the $F_{AI}$ step.
\end{proof}

\section{The limit of the method}\label{sec:limit}

Iterating the optimal step of \S\ref{sec:ode}, starting from $Y=1-X$, produces the
following values of $e^{F(1)}$: $3.85163$, $3.78361$, $3.77224$, $3.76958$, $3.76910$,
$3.76899$, $3.76897$, $3.76897$. The explicit links of Table~\ref{tab:results} trail these
values by about $7.5\cdot10^{-4}$, because of the safety shifts. As $\lambda\to0$ the optimal
step has a closed form. If $g'(0)=a$ for the new exponent and $b$ for the previous one,
then the best $M\sim c\lambda$ has $1/c+1/(c+e^{-a})=1$, and
\[
\lim_{\lambda\to0}\Phi/\lambda=1+a-\tfrac12(c+e^{-a})+\tfrac12\log c+\tfrac12\bigl(\log(c+e^{-a})-b\bigr).
\]
For GNNW's $F_{AI}$ ($a=-0.3864$, $b=-0.25$) this limit equals $6.31\cdot10^{-5}$, so that
function already sits close to the edge of what one step allows near $0$.

These numbers are not proved. They come from a discretised ODE, and the iteration's start
value near $\lambda=0$ is taken from a proved bound rather than optimised. We nevertheless
expect the true limit of repeated applications of Theorem~\ref{thm:14} and
Lemma~\ref{lem:15} to be close to $3.769$. Going substantially further presumably needs a
change to the framework itself, for instance a better analogue of Lemma~\ref{lem:15} or a
stronger inductive statement.

\section{Limitations}
\begin{itemize}
\item The argument relies on the correctness of~\cite[Theorem~14 and Lemma~15]{GNNW}. We
have checked how their hypotheses are used (\S\ref{sec:gnnw}), but we have not
re-verified the whole of their proof.
\item The two verification programs are independent of each other. Neither has been
formally verified, and human review of the code is welcome.
\item The improvement over~\cite{GNNW} is a refinement of their method, which they
anticipated could be pushed further.
\end{itemize}

\section*{Acknowledgements and use of AI}
This work was carried out by the author with extensive use of the AI assistant Claude
(Anthropic), through Claude Code. The assistant wrote the software, ran the computations
and drafted this manuscript under the author's direction. The author is responsible for
the content. GNNW's Remark~17 likewise reports an AI-generated candidate, and
Theorem~\ref{thm:ai} confirms it.

\appendix
\section{Reproducibility}\label{app:repro}
The code, data and Lean files are deposited with this preprint. To reproduce, install the
package with \texttt{pip install -e .[dev,audit]} and run
\begin{center}\ttfamily
python scripts/certify\_all.py\\ python scripts/certify\_tails.py\\ python scripts/audit\_all.py
\end{center}
The tests run with \texttt{pytest}. Software: Python~3.12, mpmath~1.3.0, python-flint~0.9.0,
SciPy~1.18.0, NumPy~2.4.6, Lean~4.35.0 with Mathlib~v4.35.0.
SHA-256 checksums of the certified data files (LF line endings) are listed in
\texttt{data/SHA256SUMS}.

\end{document}